\documentclass[11pt]{article}
\usepackage[margin=1in,top=0.84in,bottom=0.84in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Ag}{\mathcal A_g}
\newcommand{\End}{\operatorname{End}}
\newcommand{\codim}{\operatorname{codim}}
\title{The Andreotti--Mayer Codimension Bound\\under the Endomorphism-Ring Hypothesis}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We establish the codimension-inequality part of Ciliberto and van
der Geer's Andreotti--Mayer Conjecture~1.1. If \(1\le k\le g-3\)
and \(X\) is an irreducible component of \(N_{g,k}\) whose general
member has endomorphism ring \(\mathbb Z\), then
\(\codim_{\Ag}X\ge\binom{k+2}{2}\).
The Hodge-generic case follows from a theorem of Grushevsky,
Mondello, and Salvati Manni. For the complementary case we prove
that a proper special subvariety of \(\Ag\) meeting the
endomorphism-ring-\(\mathbb Z\) locus has dimension at most \(g\).
This also rules out equality for that case. The classification of
all equality components is not asserted.
\end{abstract}

We work over \(\mathbb C\). Let \(N_{g,k}\) be the locus of principally
polarized abelian varieties of dimension \(g\) for which the singular
locus of the theta divisor has dimension at least \(k\).

\begin{lemma}
If a proper special subvariety \(S\subset\Ag\) contains a point
represented by an abelian variety \(A\) with \(\End(A)=\mathbb Z\),
then \(\dim S\le g\).
\end{lemma}

\begin{proof}
The zero-dimensional case is immediate. Represent \(S\) by a
subdatum of the Siegel datum, after a finite level cover and the
appropriate Hecke translation. These operations do not change its
dimension or the rational endomorphism algebra of the lifted point.
Write \(G\) for the connected reductive group in this subdatum
and \(V\) for its faithful rational symplectic similitude
representation of dimension \(2g\). The Hodge morphism of the
lifted point factors through \(G_{\mathbb R}\), so its
Mumford--Tate group is contained in \(G\).
A rational Hodge endomorphism of \(H^1(A,\mathbb Q)\) is induced by
a rational endomorphism of \(A\). Thus
\[
 \mathbb Q\ \subseteq\ \End_G(V)\ \subseteq\
 \End_{\mathrm{MT}(A)}(V)=\mathbb Q .
\]
Commutants commute with extension of scalars. Reductivity now
implies that \(V_{\mathbb C}\) is irreducible: two nonzero summands
would yield a nonscalar projector. The centre acts by scalars, so
the derived group acts irreducibly as well.

On the simply connected cover of the complex derived group, write
\(V_{\mathbb C}=\bigotimes_{i=1}^s V_i\), the tensor product of
irreducibles for the geometric simple factors. Each factor acts
nontrivially because the original representation is faithful.
By \cite[Lemma~3.6]{GMST}, at most one noncompact real simple factor
can act nontrivially on an irreducible constituent of a symplectic
Shimura representation. Hence there is just one noncompact real
factor. Each rational adjoint simple factor must have a noncompact
real conjugate by the Shimura axioms
\cite[Remark~2.8(a)]{GMST}. Consequently \(G^{\rm ad}\) is
\(\mathbb Q\)-simple and Galois permutes the geometric simple factors
transitively \cite[Corollary~2.7]{GMST}.
Since the full tensor representation is rational, uniqueness of
the factor representations on the simply connected product gives
\(\dim V_i=m\) for all \(i\), and \(2g=m^s\).
The dimension of \(S\) is the domain dimension of the sole
noncompact real factor.

If \(s\ge 2\), that domain dimension is at most \(m^2/4\) by
\cite[Table~2]{GMST}. Indeed, the unitary standard case is bounded
by \(p(n-p)\le n^2/4\) with \(m=n\); in the unitary exterior-power
case \(m\ge n\) and the domain dimension is \(n-1\).
The standard orthogonal and symplectic cases have \(m=2r\) and
dimensions \(r(r-1)/2\) and \(r(r+1)/2\), respectively.
For the even and odd spin cases the corresponding pairs are
\((m,\dim S)=(2^{p-1},2p-2)\) and \((2^p,2p-1)\);
the tabulated lower indices \(p\ge3\) and \(p\ge2\) give the
same bound. The \(\mathrm{SL}_2\) row is immediate. Therefore
\(\dim S\le m^2/4\le g/2\) in this case.

If \(s=1\), the one irreducible representation must itself be
symplectic: the derived group preserves the alternating form on \(V\).
Only the symplectic rows of the same table are relevant. The
standard symplectic representation, including dimension two, has
full symplectic derived image and thus full Siegel domain, which
is excluded. The odd orthogonal spin case with \(p=2\) also has
full symplectic image, by the type \(B_2=C_2\) isomorphism.
For the other symplectic odd spin cases \(p\equiv1,2\pmod4\)
and \(p\ge5\), giving \(2p-1\le2^{p-1}=g\).
For the symplectic even half-spin case \(p\equiv2\pmod4\)
and \(p\ge6\), giving \(2p-2\le2^{p-2}=g\).
The symplectic exterior power has \(n=2c\) with \(c\) odd and
\(c\ge3\). Its dimension gives
\[
 n-1\ \le\ \tfrac12\binom{n}{2}\ \le\
 \tfrac12\binom{n}{c}=g .
\]
These exhaust the symplectic possibilities. In particular we have
used Table~2, which applies to the individual simple factor of
a possibly coupled representation, not the decoupled
classification in Table~3.
\end{proof}

\begin{theorem}
For \(1\le k\le g-3\), every irreducible component \(X\subset
N_{g,k}\) whose general member has endomorphism ring \(\mathbb Z\)
satisfies
\[
 \codim_{\Ag}X\ \ge\ \binom{k+2}{2}.
\]
If \(X\) is not Hodge generic the inequality is strict.
\end{theorem}

\begin{proof}
The Hodge-generic case is \cite[Corollary~B1]{GMS}. Otherwise
\(X\) is contained in a proper special subvariety \(S\);
one can use the smallest such subvariety by
\cite[Theorem~2.14]{GMST}. It contains a member with
endomorphism ring \(\mathbb Z\). Applying the lemma gives
\[
 \codim_{\Ag}X\ \ge\ \frac{g(g+1)}2-g
     =\frac{g(g-1)}2
     >\binom{g-1}{2}\ \ge\ \binom{k+2}{2}.
\]
\end{proof}

The theorem addresses the inequality in \cite[Conjecture~1.1]{CvdG}.
The claim that the equality components in the full range are
exactly the stated hyperelliptic and Jacobian loci is separate.

\noindent AI tools used: ChatGPT
\end{document}